\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A certified switch of the principal inverse radius in a logarithmic-rational scalar kernel},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}

\newcommand{\Ree}{\operatorname{Re}}
\newcommand{\Imm}{\operatorname{Im}}
\newcommand{\dd}{\mathrm d}
\title{A certified switch of the principal inverse radius in a logarithmic--rational scalar kernel}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ \small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}\\ \small \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We consider the inverse Taylor germ of a stipulated scalar equation with a principal logarithmic kernel mixed with a rational kernel. On the exact parameter interval $[0.0685113,0.0685114]$, we prove that its convergence radius is the smaller modulus of one real and two conjugate nonreal critical values. A parameter-dependent polygon excludes every nearer singularity of the principal germ, and a strict curvature certificate proves accessibility of the active folds. The radius increases and then decreases across a unique switch lying between $0.06851134234605$ and $0.06851134234607$. At the switch all three distinct square-root singularities lie on the same convergence circle. Two outward-rounded interval certificates, using distinct logarithm evaluations and root and contour tests, accompany the proof. The conclusion concerns this scalar model and the stated local parameter interval only.
\end{abstract}

\section{Model and result}
Define the holomorphic functions (with the removable value at $z=0$)
\begin{align}
K_0(z)&=-\log(1-z)/z,&
K_1(z)&=\frac{1-2z}{1-2z+2z^2},\\
K(z;\lambda)&=(1-\lambda)K_0(z)+\lambda K_1(z),&
F(z,q;\lambda)&=z-qK(z;\lambda)/3.
\end{align}
Here $\log$ is the principal logarithm, and $K(0;\lambda)=1$. The equation $F=0$ uniquely defines a germ $Z(q;\lambda)$ with $Z(0;\lambda)=0$ since $F_z(0,0;\lambda)=1$. Let $R(\lambda)$ be its Taylor radius, and whenever $K\ne0$ write $Q(z;\lambda)=3z/K(z;\lambda)$. Equality of two candidate critical moduli alone need not identify $R$: the corresponding inverse branches may be inaccessible from the germ, or another obstruction may intervene.

\begin{theorem}\label{thm:main}
On $J=[0.0685113,0.0685114]$ there exist simple critical points $r\in\mathbb R$, $c$ in the upper half-plane, and $\bar c$, with $r,c$ in disks of radius $e=5\cdot10^{-6}$ about the exact rational centers
\begin{align*}
r_0&=0.723564888369150120251666632328891369,\\
c_0&=0.392011046307157654591303658848003572\\
   &\qquad+i\,0.443050209219020620502395143232095880.
\end{align*}
Their critical values are distinct. For every $\lambda\in J$,
\begin{equation}\label{eq:radius}
 R(\lambda)=\min\{|Q(r;\lambda)|,|Q(c;\lambda)|\}.
\end{equation}
The only singularities on the convergence circle are the critical values attaining this minimum; all are simple square-root branch points. A unique switch $\lambda_*$ satisfies
\begin{align}
0.06851134234605&<\lambda_*<0.06851134234607,\label{eq:switch}\\
1.3531305110399914&<R(\lambda_*)<1.3531305110400341.\label{eq:rad}
\end{align}
The radius is strictly increasing to the left of $\lambda_*$ in $J$ and strictly decreasing to its right.
\end{theorem}

\section{Critical-point and monotonicity certificate}
In the following $\lambda\in J$ unless specified. Put $g=K-zK'$, where primes indicate $z$ derivatives. Then
\begin{equation}
 Q'=3g/K^2,\qquad g'=-zK'',\qquad g''=-K''-zK'''.
\end{equation}
All modeled singularities of $K$ are outside both stated disks: the cut $[1,\infty)$ and the rational poles $(1\pm i)/2$. The disks also avoid zero. Taylor's integral remainder on the circle about either center $z_0$, of radius $e$, gives
\begin{equation}\label{eq:root}
 |g(z)-g'(z_0)(z-z_0)|\le |g(z_0)|+
 \frac{e^2}{2}\sup_{|w-z_0|\le e}|g''(w)|<e|g'(z_0)|.
\end{equation}
The final strict inequality is certified uniformly on $J$ by the first supplied checker (see Sec.~\ref{sec:checks}). Rouch\'e's theorem therefore gives exactly one zero of $g$ in each disk counted with multiplicity. Conjugation forces the real-disk root to be real and supplies the conjugate of the upper root. A second certificate, with a different evaluation of $K_0$, uses the contraction $z\mapsto z-g(z)/a$, where $a=-8.026$ or $-17.845+12.237i$ respectively. If $\beta$ is an upper bound for $|1-g'(z)/a|$ on the corresponding disk, it certifies
\[
\beta<0.01,\qquad |g(z_0)/a|+\beta e<e.
\]
The contraction maps the closed disk strictly into itself by integration along line segments. It has one fixed point, and $g'\ne0$ there. It also certifies $K\ne0$ throughout these disks. By simplicity and uniqueness within the disks the critical branches are locally analytic in $\lambda$ everywhere in $J$, and $Q''=3g'/K^2\ne0$ at the critical points.

Criticality eliminates the derivative of the root in differentiating its critical value:
\begin{equation}\label{eq:slopes}
\frac{\dd}{\dd\lambda}Q(z(\lambda);\lambda)
=-Q(z(\lambda);\lambda)\frac{K_1(z(\lambda))-K_0(z(\lambda))}{K(z(\lambda);\lambda)}.
\end{equation}
The first checker bounds $\Ree(\bar Q\,\dd Q/\dd\lambda)$ in $[2.8775,2.8801]$ for $r$ and in $[-3.1238,-3.0995]$ for $c$. The second independently encloses these quantities in $(2.8783,2.8793)$ and $(-3.1219,-3.1013)$, respectively. These are half the derivatives of the squared moduli. It also proves $Q(r)>0$ and $0.84<\Imm Q(c)<0.85$, so the three critical values are nonzero and distinct. Thus $|Q(r)|$ increases and $|Q(c)|$ decreases strictly, even at equality of their moduli.

\section{The principal Taylor disk}
Let $d=1-i$, and let $D_\lambda$ be the interior of the polygon whose upper boundary is the ordered list
\begin{equation}\label{eq:poly}
p=(r,\ r+0.2i,\ c+0.12d,\ c-0.12d,\ 0.1+0.65i,\ -0.8+0.65i,\ -0.8),
\end{equation}
closed by reflection across the real axis. The small critical boxes in Theorem~\ref{thm:main} imply that the upper-right graph has increasing heights $0,0.2$, approximately $0.32305,0.56305$, and $0.65$, all with positive horizontal coordinate. The remaining upper horizontal segment and left vertical part close this graph without self-intersection, and zero is in the interior. All real parts are below $0.724$. At height $0.5$, the upper-right edge has horizontal coordinate $\Ree c+\Imm c-0.5<0.336$. Hence $(1+i)/2$ lies outside the polygon and, by reflection, so does $(1-i)/2$. The logarithmic cut is outside as well. Thus $K$ and $F(\cdot,q;\lambda)$ are holomorphic in a neighborhood of $\overline{D_\lambda}$.

Let $R_b=1.353855026179874$, a rational upper bound for both critical moduli. The interval certificates establish the following strict inequalities on the actual moving boundary, uniformly in $\lambda$. Parameters on all edge segments are real.
\begin{enumerate}
\item Along $z=r+it$, $|t|\le0.025$, the tangential second derivative of $|Q(z)|^2$ is strictly positive, with $K\ne0$. The same holds on $z=c+td$, $|t|\le0.025$, and the conjugate segment.
\item Everywhere else on the boundary, the nondivided inequality
\begin{equation}\label{eq:far}
9|z|^2-R_b^2|K(z)|^2>0
\end{equation}
holds. No nonvanishing assumption on $K$ is needed for this inequality.
\end{enumerate}
The first checker separately verifies adequate divided inequalities on the far portions by comparing $|Q|$ with the outward upper endpoint of the two critical moduli. The second checker evaluates \eqref{eq:far} directly; the latter is the precise inequality needed below. The contact curvature tests use respectively the formulas
\begin{align}
\frac{\dd^2}{\dd t^2}|Q(z+td)|^2
 &=2|Q'(z+td)d|^2+2\Ree\bigl(Q''(z+td)d^2\overline{Q(z+td)}\bigr),\label{eq:curv}\\
\frac{\dd^2}{\dd t^2}\frac{9S}{T}
 &=\frac{9}{T^3}(S''T^2-2S'T'T-ST''T+2S(T')^2),\label{eq:curv2}
\end{align}
where $S=|z+td|^2$, $T=|K(z+td)|^2$ and the primes in \eqref{eq:curv2} indicate real $t$ derivatives. Specifically, $S'=2\Ree(\bar z_t d)$, $S''=2|d|^2$, $T'=2\Ree(\bar K K'd)$, and $T''=2|K'd|^2+2\Ree(\bar K K''d^2)$ at $z_t=z+td$. For the real contact the direction is $i$ instead of $d$. The second method requires $T>0$ and the numerator positive across each near segment. Since the first tangential derivative vanishes at each critical point, strict convexity gives a strict minimum at that contact, not merely a stationary value.

Put $\rho=\min(|Q(r)|,|Q(c)|)$. For $|q|<\rho$, the above tests give
\[
 |qK(z)/3|<|z|\qquad (z\in\partial D_\lambda).
\]
On near segments this follows from the contact minima; on far segments it follows from \eqref{eq:far} and $\rho<R_b$. Rouch\'e applied to $F=z-qK/3$ yields one zero in $D_\lambda$ counted with multiplicity, since $z$ has one. The zero must be simple. Uniqueness and the analytic implicit-function theorem glue the roots into one holomorphic function throughout $|q|<\rho$; at $q=0$ the root is zero. It is therefore the required principal germ, and $R(\lambda)\ge\rho$. This argument controls the whole disk without counting roots on other sheets.

\section{Accessible folds and the switch}
Consider any contact $z_*$ attaining $\rho$. At criticality, \eqref{eq:curv} reduces to $2\Ree(Q''v^2\bar Q)$ in a tangential direction $v$. The strict positive value changes to its negative when $v$ is multiplied by $i$. An inward perpendicular direction is the negative real direction at $r$, $-1-i$ at $c$, and its reflection at $\bar c$. Consequently $z_t=z_*+t v_{\rm in}$ is interior and $|Q(z_t)|<\rho$ for all sufficiently small $t>0$. By the unique root in the disk, $Z(Q(z_t))=z_t$. Thus the germ reaches $z_*$ as $q$ approaches $Q(z_*)$. If it extended holomorphically through that value, it would take the value $z_*$ there by continuity; near the value the identity $Q(Z(q))=q$ would then force $Q'(z_*)Z'(Q(z_*))=1$, impossible.

Since $Q''(z_*)\ne0$, the local factorization
\[
 Q(z)-Q(z_*)=(z-z_*)^2 h(z),\qquad h(z_*)\ne0
\]
shows that the singularity is a square root: choose a local analytic square root of $h$ and invert $(z-z_*)\sqrt{h(z)}$ by the implicit-function theorem. This proves $R(\lambda)\le\rho$. At every other point of the radius circle, there is no contour zero, by the strict far and noncontact inequalities and, at active contacts, the phase mismatch. In a neighborhood of such a $q$, the argument principle therefore keeps the number of interior roots, counted with multiplicity, equal to one as in the open disk. That root is simple and extends the germ analytically. All boundary-circle singularities have now been classified.

At the exact rational endpoints of the bracket in \eqref{eq:switch}, the tiny disks of radius $10^{-30}$ stated in both checkers are strictly contained in the corresponding uniform disks, by direct center-distance bounds. The first method gives the gap $|Q(r)|-|Q(c)|$ in
\[
(-4.084,-4.082)10^{-14}\quad\text{and}\quad(4.770,4.772)10^{-14},
\]
respectively. The independent squared-gap enclosures are
\[
(-1.10502,-1.10501)10^{-13}\quad\text{and}\quad(1.29113,1.29115)10^{-13}.
\]
The opposite strict monotonicity in \eqref{eq:slopes} and continuity imply a unique zero of the gap, with the real contact active on the left and the conjugate contacts active on the right. At the zero, all three distinct critical values are active. The real modulus at the lower bracket endpoint is strictly greater than the lower bound in \eqref{eq:rad} and at the upper endpoint strictly less than its upper bound. Its strict monotonicity gives \eqref{eq:rad}. This completes the proof of Theorem~\ref{thm:main}.

\section{Reproducible interval certificate}\label{sec:checks}
The inequalities used above are finite, outward-rounded interval tests. Both complete executable scripts accompany this article; they use Python 3 and \texttt{mpmath.iv} at 45 and 65 decimal digits respectively. Rational endpoint conversions use integer numerators and denominators with outward rounding. Every accepting comparison is strict and uses a bounding interval endpoint; a sampled sign is never accepted as a bound on a segment. The two scripts use distinct evaluations and root and curvature tests as follows.

\paragraph{Method 1 (logarithmic recurrence).}
On all accepted boxes, $\Ree(1-z)>0$ and
\[
\log w=\tfrac12\log((\Ree w)^2+(\Imm w)^2)+i\operatorname{atan2}(\Imm w,\Ree w)
\quad (w=1-z).
\]
Set $D=1-2z+2z^2$, $U=1-2z$, $A_j=K_0^{(j)}$, $B_j=K_1^{(j)}$. For $j\ge1$ the recurrences are
\begin{align*}
 zA_j&=(j-1)!/(1-z)^j-j A_{j-1},\\
 DB_j&=U^{(j)}-jD'B_{j-1}-2j(j-1)B_{j-2},
\end{align*}
where the last term is absent for $j=1$. These follow by differentiating $zK_0=-\log(1-z)$ and $DK_1=U$. The checker applies \eqref{eq:root} using $g''$, \eqref{eq:slopes}, and \eqref{eq:curv} with
\[
Q''=-3zK''/K^2-6gK'/K^3.
\]
Its upper bound on the maximum critical modulus is below $R_b$. Directed evaluations on the original boxes produce the slope and endpoint enclosures reported above.

\paragraph{Method 2 (series, contractions, and nondivided tests).}
For root disks one uses the independent Taylor evaluations
\[
 K_0^{(j)}(z)=\sum_{n\ge0}\frac{(n+j)!}{n!(n+j+1)}z^n,\quad j=0,1,2.
\]
The certified square boxes around the roots lie inside $|z|<3/4$. For $N=400$, each coefficient in the three series is bounded by $(n+2)^2$, and the successive majorant ratio for $n\ge N$ is less than $0.76$. Thus the tail modulus is at most $(N+2)^2(3/4)^N/0.24$. Enclose its real and imaginary parts separately by this bound. The rational summand is differentiated by the quotient rule:
\[
K_1'= -2/D-UD'/D^2,\qquad
K_1''=4D'/D^2-4U/D^2+2U(D')^2/D^3.
\]
This method certifies Banach contractions, critical phases, opposite slopes and the squared endpoint gaps.

For the moving contour, use $w=z/(2-z)$. When $\Ree z<1$, $|w|<1$ and the series
\[
 L=-\log(1-z)=2\sum_{n\ge0}\frac{w^{2n+1}}{2n+1}
\]
holds by exponentiation and agreement of branches at zero. The checker accepts only boxes with $|w|<3/4$ and nonzero denominators. At $M=70$ the tail is bounded by $2(3/4)^{2M+1}/((2M+1)(1-9/16))$. With $L$ thus enclosed,
\[
K_0=L/z,\quad K_0'=\frac1{z(1-z)}-\frac L{z^2},\quad
K_0''=\frac1{z(1-z)^2}-\frac2{z^2(1-z)}+\frac{2L}{z^3}.
\]
The second curvature formula \eqref{eq:curv2} and the nondivided inequality \eqref{eq:far} avoid differentiating a complex quotient in the edge tests. Boxes with unverified denominators or undecided signs are subdivided, never accepted.

\paragraph{Coverage.}
Both tests enclose $r,c$ by their full uniform boxes and $\lambda$ by $J$ simultaneously, so each test covers its entire family of moving edges. They start with the rational parameter intervals in Table~\ref{tab:cover} and bisect until every leaf passes, with depth cap 26. The non-contact vertex edges are $p_j+t(p_{j+1}-p_j)$, $0\le t\le1$, with zero-based indices in \eqref{eq:poly}. The table gives the actual leaf counts and largest recursion depths. Reflection supplies all lower edges, including the negative real-contact parameter half. The results certify continuous coverage, not just pointwise approximations.

\begin{table}[ht]
\centering
\caption{Upper boundary coverage: accepted leaves and maximum depth.}
\label{tab:cover}
\begin{tabular}{lllrr}
\toprule
Test & Parameterization & Interval & Method 1 & Method 2\\
\midrule
Near & $r+it$ & $[0,0.025]$ & $(1,0)$ & $(1,0)$\\
Near & $c+td$ & $[-0.025,0.025]$ & $(128,7)$ & $(41,6)$\\
Far & $r+it$ & $[0.025,0.2]$ & $(45,8)$ & $(16,6)$\\
Far & $c+td$ & $[-0.12,-0.025]$ & $(86,9)$ & $(32,7)$\\
Far & $c+td$ & $[0.025,0.12]$ & $(101,9)$ & $(34,7)$\\
Far & edges $j=1,3,4,5$ & $[0,1]$ & $(44,6),(14,5)$ & $(16,4),(6,3)$\\
 & & & $(12,4),(3,2)$ & $(6,3),(1,0)$\\
\bottomrule
\end{tabular}
\end{table}

\section{Scope and relation to the uniform-density kernel}
Amoretti, Anselmi and Brattan~\cite{AAB}, in their uniform relaxation-density example (v1, Eqs.~(78)--(91)), use $u=1-i\omega\tau_*$ and $q_p=c_{\rm phys}k^2\tau_*^2$. Their scalar spectral curve $q_p=-(1-u)^2/\log u$ agrees with our $z=1-u$, $q=3q_p$ at $\lambda=0$. They identify a real pole collision and its local square-root behavior, distinguishing the resulting convergence upper bound from equality, which requires excluding closer complex-momentum singularities. Their power-law example varies the endpoint density exponent and studies real-momentum termination, including collision approaching the continuum endpoint. In contrast, our parameter varies the stipulated logarithmic--rational mixture, and the proved switch compares one real fold with a pair of nonreal folds, all away from the cut and poles. The contour establishes the actual principal Taylor radius throughout $J$. The rational term is a model assumption, not a derivation from a microscopic relaxation spectrum, positivity or KMS. This theorem makes no claim about a global maximizing parameter, the entire broader interval $[0.065,0.072]$, branches on other sheets, or microscopic transport.

\paragraph{Reproducibility.}
The accompanying source archive includes both complete interval checkers and compilation instructions. The interval certification is reproducible numerical analysis with explicit analytic error bounds, not a proof-assistant formalization.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation.

\end{document}